\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,mathtools,microtype,xcolor,fancyhdr}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\definecolor{navy}{HTML}{143452}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}

\newcommand{\PP}{\mathcal P}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\shorttitle}{Depth on the moment curve}
\author{Etsuo Kato}
\date{28 December 2026}

\title{\color{navy}Maximum halfspace depth on the moment curve\\[5pt]\large Uniqueness in every dimension and exact values through dimension seven}
\begin{document}
\maketitle
\begin{abstract}
Let $X$ be uniform on $[-1,1]$. We study the maximum halfspace depth $d_m$ for the law of $(X,\ldots,X^m)$. We prove that the deepest point is unique in every dimension. The proof uses a threshold version of the single-interval principle of Arestov and Raevskaya. We express feasibility by moment matrices and show that an endpoint constraint must be active at a symmetric maximizer. Orthogonality then rules out any displacement within the set of maximizers. In dimensions four through seven we specify the maxima by irreducible polynomials and rational isolating intervals, with exact identities and certified interval tests. The algebraic degrees in dimensions one through seven are $1,2,3,8,5,34,10$. We also obtain $1/d_{2k-1}\ge k+1+10^{-2}$ for $k\ge2$ and show that $d_m$ has order $m^{-1}$.
\end{abstract}

\section{The problem}
Consider a sample drawn by choosing a parameter uniformly and evaluating several powers of it. A hyperplane cuts this distribution into sign sets of a polynomial. The shape of a halfspace of small probability can therefore become complicated as the dimension grows. Even in dimension four a halfspace can select three separate pieces of the curve.

Write $\gamma_m(x)=(x,x^2,\ldots,x^m)$, $m\ge1$. For $\mu\in\R^m$ put
\[
 L_\mu(p)=p_0+\sum_{j=1}^m p_j\mu_j,\qquad
 \lambda(p)=\tfrac12|\{x\in[-1,1]:p(x)>0\}|,
\]
where $p=\sum_{j=0}^m p_jx^j\in\PP_m=\R[x]_{\le m}$ and $|\cdot|$ is Lebesgue measure. Our quantities are
\[
 D_m(\mu)=\inf_{0\ne p\in\PP_m,\ L_\mu(p)=0}\lambda(p),
 \qquad d_m=\max_{\mu\in\R^m}D_m(\mu).
\]
These are Tukey depth and its maximum \cite{tukey,dg,nagy}. A nonzero polynomial has finitely many roots, so open and closed halfspaces give the same depth here. Uniformity refers to the parameter, not arc length. For comparison, \cite{depth} treats the computation of central regions of finite samples. In this paper we optimize the target for a fixed continuous distribution supported on a curve.

\begin{theorem}\label{th:main}
For every positive integer $m$, the deepest point is unique. Its odd coordinates vanish. The following table specifies the depth to the precision shown, with exact definitions in Sections~\ref{sec:small} and \ref{sec:cert}. The last column is $[\mathbb Q(d_m):\mathbb Q]$.
\begin{center}
\begin{tabular}{rrrl}
\toprule
$m$&$d_m$ (rounded)&degree&method\\\midrule
1&0.500000000&1&median\\
2&0.414213562&2&scalar inequalities\\
3&0.326094808&3&two contacts\\
4&0.284561234&8&algebraic certificate\\
5&0.243171171&5&algebraic certificate\\
6&0.218574418&34&algebraic certificate\\
7&0.194270141&10&algebraic certificate\\\bottomrule
\end{tabular}
\end{center}
\end{theorem}

The pattern $[\mathbb Q(d_m):\mathbb Q]=m$ for odd $m$ fails at $m=7$. Sections~4 and 5 prove the finite claims independently of the general uniqueness argument in Section~7. Section~6 supplies the strict gap used in that argument.

\subsection*{Relation to earlier work}
For a nonnegative integrable weight $\rho$ of integral one on $[-1,1]$, put $\mu_j=\int x^j\rho(x)\dd x$. Then $2D_m(\mu)$ is precisely the minimum Lebesgue measure in the zero-mean problem of Arestov and Raevskaya \cite{ar}. Their Lemma~1 and Theorem~1 already reduce that problem to a single interval. They perturb two roots while preserving the mean. Our proof below moves a gap to its limit while maintaining a one-sided inequality for an arbitrary normalized functional. We use this version to vary the target and to test feasibility simultaneously in all directions.

The distinction affects the order of the answer. At the barycenter ($\rho=1/2$), \cite[Theorem~3]{ar} gives twice the depth as one minus the largest zero of the degree-$r$ Jacobi polynomial with parameters $(0,0)$ for $m=2r-1$ and $(0,1)$ for $m=2r$. By the Mehler--Heine asymptotics \cite[Section~8.1]{szego} this is of order $m^{-2}$. Maximizing improves the order to $m^{-1}$. In the trigonometric problem of Taikov and Babenko \cite{bab}, averaging over rotations makes the origin deepest for the uniform curve $(\cos jt,\sin jt)_{j=1}^r$, with depth $1/(r+1)$. Reflection here only removes the odd coordinates.

For other uses of polynomial lifting and centerpoints see \cite{nets}. The ray basis theory \cite{ray} bounds the dimension of the median set by $m-2$ for $m\ge2$ under smoothness and contiguous support. Here hyperplanes have zero mass and every open slab separating two positive masses has positive mass by continuity of the parametrization. The bound gives planar uniqueness but allows positive dimension for $m\ge3$. For $m\ge2$ our law is singular with respect to ambient Lebesgue measure. The extensions of Dupin's theorem requiring a smooth Lebesgue density and additional integrability, as discussed in \cite[Section~3.3]{survey}, therefore do not apply directly. Paindaveine and Van Bever compute the maximum depth for a class of permutation-invariant distributions on the probability simplex \cite{simplex}.

Our contact test is a finite linear-algebraic version of the supporting-halfspace argument. Section~7 exploits the polynomial structure to obtain uniqueness without a rank hypothesis.

\section{Eliminating separated positive intervals}
A sign interval is understood up to isolated zeros across which the sign does not change. Fix $0<h<1$ and write $L=L_\mu$. Then
\begin{equation}\label{eq:test}
 D_m(\mu)\ge h\quad\Longleftrightarrow\quad
 L(p)<0\ \text{ for every nonzero }p\in\PP_m\text{ with }\lambda(p)<h.
\end{equation}
Indeed a violating polynomial can be replaced by $p-L(p)$, whose positive set is no larger. A constant cannot violate the right side. This also shows that depth superlevel sets are convex. They are closed since for each unit normal $v$ the probability of $v\cdot(\gamma_m(X)-\mu)>0$ is continuous in $\mu$. The compact convex hull of the curve contains every point of positive depth. Any $m+1$ distinct parameters give affinely independent points by the Vandermonde determinant. At an interior point every direction therefore cuts off positive mass. Joint continuity in $(v,\mu)$ for unit $v$ follows by dominated convergence since the limiting polynomial has only finitely many zeros. Compactness of the unit sphere gives positive depth. Hence a maximizer exists. Reflection $x\mapsto-x$ preserves depth, so averaging with the reflected point gives a symmetric maximizer.

\begin{theorem}[Single-interval reduction]\label{th:gap}
In \eqref{eq:test} it suffices to test polynomials having at most one positive sign interval.
\end{theorem}
\begin{proof}
Choose a violation with as few positive intervals as possible. If two successive positive intervals have outer endpoints $\alpha,\beta$ and separating gap $(r,q)$, factor
\[
 p=(x-r)(x-q)\Phi,\qquad \alpha<r<q<\beta.
\]
Then $\Phi\ge0$ throughout $[\alpha,\beta]$, including at any remaining even-order zeros. If $L(\Phi)\ge0$, the function
\[
 \delta\longmapsto L((x-r-\delta)(x-q-\delta)\Phi)
\]
is convex on $[\alpha-r,\beta-q]$. At one endpoint its value is at least $L(p)$. The gap has kept its length and one positive interval has disappeared. If $L(\Phi)<0$, move the two roots to $r-\delta,q+\delta$ with $\delta=\min(r-\alpha,\beta-q)$. The change in expectation is $-\delta(q-r+\delta)L(\Phi)>0$ and the positive length decreases. In both cases the sign outside $[\alpha,\beta]$ is unchanged and the leading coefficient is preserved. This contradicts minimality, including when $\alpha$ or $\beta$ is a domain endpoint.
\end{proof}

\paragraph{Role of uniformity.}
For any absolutely continuous parameter law the threshold test and convexity still hold with $\lambda$ interpreted as probability. Reflection requires a symmetric law. Translating a gap preserves its length but can change its probability under a nonconstant density. This is where the convex case of the proof uses uniformity. The equal-length parametrization in Section~3 and the affine rescaling of gap probabilities in Section~6 also rely on it.

\begin{cor}
For each fixed $m$, $d_m$ is algebraic and some maximizing target has algebraic coordinates.
\end{cor}
\begin{proof}
Having positive length below $2h$ is a semialgebraic condition on coefficients and $h$. One can quantify an ordered list of all distinct interior real roots, with at most $m$ entries, test signs at midpoints and sum the selected lengths. Thus \eqref{eq:test} and maximality are first-order conditions over the ordered rational field. Quantifier elimination and transfer to the real algebraic numbers give both conclusions.
\end{proof}

\section{Moment matrices and supporting polynomials}
Write $H_n(g)=(L(x^{i+j}g))_{0\le i,j<n}$ and omit matrices of size zero. Put
\[
 Q_t=(x-t)^2-h^2,\qquad b=1+x-2h.
\]
We call $L$ strictly positive if it is positive on every nonzero element of $\PP_m$ nonnegative on $[-1,1]$. For any $L$ define the following matrices.
\begin{center}
\begin{tabular}{cccc}
\toprule
$m$&$F(t)$&$J(t)$&$B$\\\midrule
$2k$&$H_k(Q_t)$&$H_{k-1}((1-x^2)Q_t)$&$H_k((1-x)b)$\\
$2k+1$&$H_k((1-x)Q_t)$&---&$H_{k+1}(b)$\\\bottomrule
\end{tabular}
\end{center}

\begin{prop}\label{prop:mat}
For $0<h<1$ and a symmetric target, $D_m(\mu)\ge h$ if and only if $L$ is strictly positive and the displayed matrices are positive semidefinite for $|t|\le1-h$.
\end{prop}
\begin{proof}
Strict positivity follows from \eqref{eq:test} by negation. For necessity, test the negative of each matrix factor times any polynomial square of the permitted degree, replacing $h$ by $s<h$. Its positive length is at most $2s$. Let $s$ increase to $h$. This argument also applies individually to the indicated factors and their reflections for nonsymmetric targets.

For sufficiency use the Markov--Luk\'acs representation on $[-1,1]$ \cite[Theorem~1.21.1]{szego}. At degree bound $2d$ a nonnegative polynomial is a sum of squares of degrees at most $d$ plus $1-x^2$ times a sum of squares of degrees at most $d-1$. At bound $2d+1$ one uses $1+x$ and $1-x$ times sums of squares of degrees at most $d$.

By Theorem~\ref{th:gap}, the only remaining case is a single positive interval of length $2s<2h$. For an interior interval with center $\xi$, write $-p=((x-\xi)^2-s^2)R$, $R\ge0$. If $|\xi|\le1-h$, the matrix conditions and reflection give $L(Q_{\xi}R)\ge0$, hence $L(-p)\ge(h^2-s^2)L(R)>0$.

For a positive interval starting at $-1$ we have $-p=(1+x-2s)R$ with $R\ge0$. The matrix $B$, together with $(1+x)b=Q_{h-1}$ and reflection, gives $L(bR)\ge0$ by the same representation. Thus $L(-p)>0$. The right endpoint is identical by reflection.

Finally, if an interior interval $(a,c)$ has center $\xi<h-1$, then $c=\xi+s<2h-1$. Write $-p=(x-a)(x-c)R$ and put $M=L(R)>0$ and $z=L(xR)/M$. The endpoint condition implies $z\ge -1+2h>c$. Since $L((x-z)^2R)\ge0$,
\[
 L((x-a)(x-c)R)\ge M(z-a)(z-c)>0.
\]
Reflect for the near-right case. This proves sufficiency.
\end{proof}

\paragraph{Necessary conditions without symmetry.}
At every target of depth at least $h$, each displayed matrix and its counterpart with factor $g(-x)$ are positive semidefinite. Only the sufficiency proof used symmetry to recover the reflected tests.

\begin{lemma}[Contacts]\label{lem:contacts}
At a feasible symmetric target, let $H_n(g)$ be singular in the table, and let $R$ have nonzero coefficient vector in its kernel. Put $P=gR^2$. The depth is exactly $h$. For any other target of depth at least $h$, the displacement has nonnegative scalar product with the nonconstant coefficient vector of $P$ and its reflection.

Take any nonempty finite collection of such rows, and let $E$ and $O$ be the blocks of even and odd columns. If $E^\top a=0$ for some vector $a$ with all entries strictly positive, then $d_m=h$. If also $\operatorname{rank}E=k$ and $\operatorname{rank}O=m-k$, where $k=\lfloor m/2\rfloor$, the deepest point is unique.
\end{lemma}
\begin{proof}
We have $L(P)=0$ and the negative set of $P$ has length $2h$, so testing $-P$ gives equality in the depth bound. The necessary conditions in Section~3 apply to asymmetric competitors as well. Writing their displacement in even and odd coordinates as $(\Delta_e,\Delta_o)$ gives the componentwise inequalities
\[
 E\Delta_e+O\Delta_o\ge0,\qquad E\Delta_e-O\Delta_o\ge0.
\]
Thus $E\Delta_e\ge0$. Since $a^\top E\Delta_e=0$ and $a>0$, we obtain $E\Delta_e=0$ and then $O\Delta_o=0$. Every competitor therefore annihilates every selected $P$ and has depth at most $h$. Under the rank assumptions, $\Delta_e=\Delta_o=0$.
\end{proof}
In Section~5 we use $k+1$ rows, the smallest number compatible with both a positive dependence and rank $k$ of $E$. This count is unnecessary for optimality alone.

\section{Dimensions one to three}\label{sec:small}
The one-dimensional statement is immediate. In dimension two put $u=L(x^2)$ at a symmetric target. The necessary inequalities are $u\ge h^2$ and $u\le1-2h$. At $h=\sqrt2-1$ take $u=h^2$. This is strictly positive in the sense above by the interval representation. The two contacts $x^2-h^2$ and $(1-x)b$ have opposite even coefficients, and the latter has nonzero linear term. Lemma~\ref{lem:contacts} applies.

In dimension three let $\sigma$ be the positive root of $4\sigma^3+4\sigma^2+\sigma-1=0$, put $u=\sigma^2$ and $h=(1-\sigma)/2$. Thus $h^2=u-u^2$. At the symmetric target with second moment $u$, strict positivity follows from $0<u<1$ by the interval representation. Here
\[
 F(t)=(t+u)^2,\qquad B=\begin{pmatrix}\sigma&u\\u&\sigma u\end{pmatrix}.
\]
At $t=-u$ and at the endpoint the contacts are $(1-x)((x+u)^2-h^2)$ and $(x+\sigma)(x-\sigma)^2$. Their quadratic coefficients are $1-2u$ and $-\sigma$ and their odd columns have determinant $2u(1-u)$ in this order. The lemma proves the claim. The cubic has no rational root.

\section{Exact certificates in dimensions four to seven}\label{sec:cert}
For $m=4,5,6,7$ respectively let
\[
 l_m=284561,\ 243171,\ 218574,\ 194270,\qquad
 I_m=(l_m/10^6,(l_m+1)/10^6).
\]
In each case $d_m$ is the unique root in $I_m$ of the following primitive polynomial, given by its coefficient list in \emph{descending} order:
\begin{align*}
 P_4&:\ (9,-12,172,-472,538,-316,100,-16,1),\\
 P_5&:\ (16,-80,148,-116,37,-4),\\
 P_7&:\ (13312,-60416,115072,-120960,79476,-37276,\\
 &\hspace{35mm}15037,-5536,1528,-244,16).
\end{align*}
For $P_6$ concatenate the rows below, starting at the upper left.
\begin{center}\small
\begin{tabular}{rrrrr}
3470769&13397562&$-352615113$&1403431920&$-446536800$\\
$-10371771792$&29726684208&$-22829862288$&$-56647196012$&170882563448\\
$-153608872164$&$-111329355344$&429862738160&$-405375506992$&$-51161657440$\\
508325013552&$-509400692002$&114269022140&247197117986&$-308239437872$\\
156655841280&$-1219944560$&$-60714421136$&53275410256&$-28033088700$\\
10558680376&$-2997574388$&651849360&$-108475664$&13633328\\
$-1261504$&82448&$-3559$&90&$-1$
\end{tabular}
\end{center}

\subsection{Construction of the witnesses}
Write $(u,v,w)=(L(x^2),L(x^4),L(x^6))$, omitting $w$ when $m<6$. Odd moments are zero. The numerical values identify the branches:
\begin{center}
\begin{tabular}{rrrr}
\toprule
$m$&$u$&$v$&$w$\\\midrule
4&.106960916884&.034646991312&---\\
5&.093815647287&.024752713516&---\\
6&.086804474390&.020931049795&.008217612562\\
7&.078850770161&.017300939711&.005965690639\\\bottomrule
\end{tabular}
\end{center}
We work in $\mathbb Q[h]/(P_m)$ at the indicated real embedding. For dimension four they are
\[
 u=\frac{9h^6+6h^5+175h^4-344h^3+215h^2-46h+1}
 {9h^6+6h^5+175h^4-128h^3-217h^2+242h-63},
 \quad v=(1+h^2)u-h^2.
\]
For dimension five take $u=(1-4h)/(4h^2-8h+2)$ and $v=(1-2h)^2u$.
For dimension six take $u,v$ from Appendix~A and set
\[
 w=\frac{h^4(u^2-v)-h^2uv+v^2}{u-h^2}.
\]
Appendix~A also specifies all three moments for dimension seven.

The search for these candidates was guided by a square factorization. For example in dimension six, $\det F(t)$ is even of degree six. Requiring a zero at the origin and a double zero in $t^2$ away from the origin gives two equations. The vanishing discriminant of $\det J$ as a quadratic in $t^2$ and $\det B=0$ supply the other two. In dimension seven we matched a sextic to the square of a cubic times its leading coefficient and imposed $\det B=0$. The verification does not require such factorizations to be necessary for optimality.

\subsection{Computer-assisted part of the proof}
The following certificate completes the proof of the exact values and degrees in Theorem~\ref{th:main}. We specify the identities, sign tests and isolating data so the checks can be implemented independently.

\begin{enumerate}
\item Each $P_m$ is irreducible over $\mathbb Q$ by exact factorization. The endpoint signs differ and the derivative excludes zero over $I_m$ after shifting its argument to the midpoint. Isolate $h$ by 500 steps of rational bisection. Evaluate signs by real balls at 640-bit precision using Arb \cite{arb}. Division in the quotient field uses a polynomial extended gcd with gcd one.
\item For even $m$ the matrices $H_{k+1}(1),H_k(1-x^2)$ are positive definite. For odd $m$, $H_{k+1}(1-x)$ is positive definite and reflection gives the other sign. This proves strict positivity. The determinant of $B$ vanishes exactly and all its smaller leading principal minors are positive.
\item For each $n$ by $n$ matrix $F,J$ present in the table, its determinant has degree exactly $2n$ in $t$ because the leading matrix coefficient is positive definite by strict positivity. Interpolate at $0,\ldots,2n$ over the quotient field. All smaller leading minors are strictly positive on $[-1,1]$, verified by recursive bisection with interval Horner evaluation. The recursion accepts an interval only when its lower bound is positive. The full determinant equals $A Q(t)^2$ with $A>0$ and $Q$ monic of degree $n$. Divide by $A$ and determine the coefficients of $Q$ in descending order by subtracting known cross terms and dividing by two. Check every coefficient of the resulting square by exact reduction modulo $P_m$. A positive definite leading block and zero or positive Schur complement give semidefiniteness.
\item Start with $B$, then take one contact from each entry below in the indicated order. Parentheses bracket a root of $Q$. In even dimensions we list one sign per reflected pair.
\begin{center}
\begin{tabular}{cll}
\toprule
$m$&$F$&$J$\\\midrule
4&$(.28,.30)$&$0$\\
5&$(-.36,-.34),(.16,.18)$&---\\
6&$0,(.44,.45)$&$(.24,.25)$\\
7&$(-.49,-.48),(-.09,-.08),(.33,.34)$&---\\\bottomrule
\end{tabular}
\end{center}
All lie in $|t|<1-h$. Exact zero roots are checked directly. The remaining roots are enclosed by opposite signs and 110 bisections. Uniqueness within a bracket is unnecessary. Take the last column of the adjugate as the coefficient vector of $R$ in Lemma~\ref{lem:contacts}. Its final entry is the positive leading minor of order $n-1$ (the empty minor is one). Form the rows of nonconstant coefficients of $gR^2$.
\item For the even columns, the determinants obtained by deleting row $j$, multiplied by $(-1)^j$ with rows numbered from zero, have signs respectively
\[
 (-,-,-),\quad(-,-,-),\quad(-,-,-,-),\quad(+,+,+,+).
\]
Cofactor expansion gives a strictly positive dependence. For each odd block at least one maximal minor excludes zero. This last test gives an independent uniqueness check in dimensions four through seven. Neither the values nor the proof in Section~7 requires it. These are ball tests on the kernel polynomials, with no differentiation of the selected roots.
\end{enumerate}
Proposition~\ref{prop:mat} and Lemma~\ref{lem:contacts} now give feasibility, optimality and uniqueness in the entire moment space. Irreducibility gives the degrees. The verifier \texttt{Depth47.py} in \texttt{anc/} checks all five steps with assertions enabled.

\section{A strict gap in odd dimensions}
\begin{prop}\label{gap}
For $k\ge2$, $1/d_{2k-1}\ge k+1+10^{-2}$.
\end{prop}
\begin{proof}
At a deepest point the strictly positive functional admits a $k$-node Gauss rule on the open interval, exact through degree $2k-1$ \cite{gauss}. Indeed strict positivity puts the point in the interior of the moment body by separation. Represent the vertices of a small surrounding simplex by finite mixtures on the curve and average with positive barycentric weights. The resulting measure has at least $2k$ distinct support points, so ordinary Gaussian quadrature applies \cite[Chapter~III]{szego}. Let $P$ be the monic product over the nodes. Each inner gap is the positive set of $-P^2/((x-z_i)(x-z_{i+1}))$ and the two outer gaps use $-P^2/(x-z_1)$ and $P^2/(x-z_k)$. All expectations vanish, so every gap has normalized length at least $d=d_{2k-1}$.

Suppose $1/d<k+1+.01$. Each normalized length is at most $1-kd<1.01d$, since the other $k$ gaps each contribute at least $d$. Send the last two nodes to $0,1$ by an increasing affine map. The right endpoint $b'$ satisfies
\[
 1/1.01<b'-1<1.01
\]
because $b'-1$ is the ratio of the last two gap lengths. Multiply each of
\[
 f_1(t)=-(t-.08)(t-1.07),\qquad
 f_2(t)=(t+.07)(t-.92)(t-b')
\]
by the squared product over the other $k-2$ nodes. The resulting degrees are $2k-2$ and $2k-1$. On the transformed domain both positive sets have length at most $.99$. One unit represents normalized length less than $1.01d$, and $.99\cdot1.01=.9999<1$. Thus both expectations are strictly negative by \eqref{eq:test}.

Let $\eta$ be the ratio of the residual weight at $1$ to that at $0$, after absorbing the squared product into the positive Gaussian weights. Then $f_i(0)+\eta f_i(1)<0$ for $i=1,2$. The first pair of values is $(-.0856,.0644)$ and the second is $(.0644b',-.0856(b'-1))$. Hence
\[
 \eta<\frac{856}{644}<1.33,\qquad
 \eta>\frac{644}{856}\cdot\frac{b'}{b'-1}>
 \frac{644}{856}\cdot\frac{2.01}{1.01}>1.49,
\]
a contradiction. All terminating decimals here are exact.
\end{proof}

For $k=1$ the uncorrected bound $1/d_1=2$ is attained.
\begin{cor}\label{order}
For every $m\ge1$,
\[
 \frac1{m+1}\le d_m\le\frac1{\lceil m/2\rceil+1}.
\]
In particular $d_m=\Theta(m^{-1})$.
\end{cor}
\begin{proof}
The lower bound is the centerpoint theorem \cite{rado}. For odd dimensions sum the $k+1$ normalized gaps above. Projection erasing the last coordinate shows $d_{m+1}\le d_m$, since every test in the smaller dimension lifts. Apply this to $2k-1,2k$.
\end{proof}

\section{Uniqueness in every dimension}
Fix $m\ge2$, $h=d_m$ and a symmetric maximizer in the relative interior of the convex set $C$ of maximizers. Such a point exists by averaging a relative interior point with its reflection. Denote its functional by $L$. We have $0<h<1/2$ by projection to dimension two. A contact is a polynomial $gR^2$ from a singular matrix of Section~3, allowing reflection and any nonzero kernel vector $R$.

\begin{lemma}\label{cover}
Every open subinterval of $(-1,1)$ meets the negative set of some contact. No $F$ or $J$ contact occurs at $|t|=1-h$.
\end{lemma}
\begin{proof}
First consider a boundary parameter. After reflection the polynomial has the form $(1+x)bS$ for $S\ge0$ nonzero of degree at most $m-2$. Indeed $Q_{h-1}=(1+x)b$. For even $m$, the factors $S$ for $F,J$ are $R^2,(1-x^2)R^2$, respectively. For odd $m$, $F$ gives $(1-x)R^2$ at $t=h-1$ and $(1+x)R^2$ after reflecting $t=1-h$, with the reflected kernel polynomial again denoted by $R$. The endpoint test gives $L(bS)\ge0$. With $z=L(xS)/L(S)$ we have $-1<z<1$ by strict positivity and
\[
 L((1+x)bS)=(1+z)L(bS)+L((x-z)^2S)>0.
\]
This excludes all such contacts.

There are only finitely many possible factors $g$ at contacts. Indeed each moving determinant has a positive leading coefficient by strict positivity. Suppose an open interval misses every negative set. Take $N$ to be integration against the uniform probability on a closed subinterval of positive length there, averaged with its reflection. Then $N(gR^2)>0$ at every contact, since a nonzero polynomial cannot vanish on an interval.

To make the perturbation precise, index all tests by the finitely many matrix types, $t=(1-h)\tau$ with $|\tau|\le1$ for moving tests, and coefficient vectors of norm one. This is a compact family. If there are no contacts, all tests already have a uniform positive lower bound and continuity allows a small increase of $h$, a contradiction. On a neighborhood of the zero set of the $L$-tests, the $N$-tests are strictly positive. On the remaining compact set the $L$-tests have a positive minimum and the $N$-tests are bounded. Thus $(1-\epsilon)L+\epsilon N$ makes all tests strictly positive for small $\epsilon>0$ and retains strict positivity on nonnegative polynomials. By compactness and continuity in $h$ we can increase $h$ slightly, contradicting Proposition~\ref{prop:mat} and maximality.
\end{proof}

\begin{cor}\label{active}
The endpoint matrix $B$ is singular.
\end{cor}
\begin{proof}
By symmetry the reflected matrix is conjugate to $B$ by the diagonal sign matrix with entries $(-1)^j$, starting at $j=0$. If $B$ were nonsingular, all negative intervals would come from finitely many interior parameters by Lemma~\ref{cover}. Their closures stay away from both endpoints, contradicting the same lemma.
\end{proof}

\begin{lemma}\label{span}
Let $V$ be the space of polynomials of degree at most $m$ spanned by
$G\PP_{n-1}$ over contacts, where $G=gR$ and $n$ is the matrix size.
Every functional corresponding to a point of $C$ annihilates $V$.
If $V$ has dimension $m$, then $C$ is a singleton.
\end{lemma}
\begin{proof}
For any other functional $L'$ in $C$, relative interior allows $L$ to be written as a strict convex combination of $L'$ and another member of $C$. A null vector of a positive combination of positive semidefinite matrices belongs to both kernels. The necessary conditions of Section~3 thus give $L'(gRS)=0$ for all $S\in\PP_{n-1}$. Since $V\subset\ker L$ and $L(1)=1$, we have $\dim V\le m$. In codimension one normalization at $1$ determines the functional.
\end{proof}

For nonzero polynomials $U,W$ of degrees $a,c\le m$, write $\Gamma=\gcd(U,W)$ and $\ell=\deg\Gamma$. We will use
\[
 U\PP_{m-a}\cap W\PP_{m-c}
 =\operatorname{lcm}(U,W)\PP_{m-a-c+\ell},
\]
where a negative index means the zero space. This follows by divisibility. In the even case below $a+c=m+2$. Thus the sum has dimension $m$ if $\ell\le1$. If $\ell\ge2$ it has dimension $m+1-\ell$, so it equals $\Gamma\PP_{m-\ell}$. When $2\ell\le m$ this includes $\Gamma^2$, impossible if the sum lies in $V$ by strict positivity.

\begin{proof}[Proof of the uniqueness assertion of Theorem~\ref{th:main}]
Take a $B$ contact and write $T=bR$. For $m=2k$, $T$ is orthogonal to $\PP_{k-1}$ under $L((1-x)\,\cdot\,)$, and for $m=2k+1$ to $\PP_k$ under $L$. In either case $T$ has the maximum allowed degree ($k$ or $k+1$) and that many distinct roots in $(-1,1)$. Indeed, if there were fewer sign changes, multiplying by the product over the sign-change roots with a suitable overall sign would give a nonzero nonnegative polynomial, still within the degree bound after including the weight, with zero expectation.

\emph{Even dimension.} Take $U=(1-x)T$ and $W=U(-x)$. Both have degree $k+1$ and the two spaces above lie in $V$. Since $1$ is not a root of $W$, $\ell\le k$. In the case $\ell\ge2$, the contradiction applies even at $\ell=k$, when $\deg\Gamma^2=m$. The dimension calculation and Lemma~\ref{span} give uniqueness.

\emph{Odd dimension.} Now $k\ge1$. Take $U=T$, of degree $k+1$. Its roots are the $k+1$ Gaussian nodes for $L$, by orthogonality and uniqueness of the monic orthogonal polynomial. They are symmetric by reflection. Since $b\mid T$, $2h-1$ is a root. It is the first node since each normalized gap is at least $h$ by Section~6. Thus both outer gaps have normalized length $h$. Proposition~\ref{gap} with $k+1$ in place of $k$ gives $(k+2)h<1$. Some inner gap therefore has length strictly greater than $2h$ in the original coordinate.

By Lemma~\ref{cover} a contact is negative somewhere in this gap. It must come from $F$ or its reflection, since endpoint tests are nonnegative there. Write $W=gR_F$ for that contact. It has degree at most $k+2$ and contains the factor $1-x$ or $1+x$. Its two interval endpoints are interior roots of $W$. If $U$ divided $W$, then $W$ would be proportional to $(1\pm x)U$, forcing both endpoints to be nodes. An interval of length $2h$ with nodal endpoints cannot meet the interior of the longer gap. Thus $U\nmid W$.

In fact $U$ and $W$ are coprime. Write $z_i,\omega_i$ for the Gaussian nodes and weights. If $W$ vanished at one node, interpolate its values on the other $k$ nodes by $S\in\PP_{k-1}$. Since $\deg(WS)\le 2k+1$, the kernel equation yields
\[
 0=L(WS)=\sum_i\omega_i W(z_i)^2.
\]
The positive weights force $W$ to vanish at every node, contrary to $U\nmid W$. Consequently $U\PP_k$ and $W\PP_{k-1}$ intersect trivially: $UA=WD$ forces $U\mid D$ and $\deg D\le k-1$. Their dimensions sum to $2k+1$ and both spaces lie in $V$. Lemma~\ref{span} proves uniqueness for odd $m\ge3$. Section~4 covers $m=1$, completing the proof.
\end{proof}

\section{Questions}
By Corollary~\ref{order}, all limit points of $md_m$ lie in $[1,2]$. Does $md_m\to2$? Since $d_{2k+1}\le d_{2k}\le d_{2k-1}$, this is equivalent to $1/d_{2k-1}-k=o(k)$, consistent with Proposition~\ref{gap}. Must the moving determinants at optimality be positive multiples of squares, as in Section~5? Endpoint singularity alone does not settle their root multiplicities.

\medskip\noindent\textbf{Reproducibility.}
The source directory \texttt{anc/} contains \texttt{Depth47.py}, \texttt{Appendix-A.json}, the reference output \texttt{checkA.log} and checksums in \texttt{SHA256.json}. From the source root in a fresh Python 3.12 environment, run with assertions enabled:\par
\noindent\texttt{python -m pip install python-flint==0.9.0}\\
\texttt{python anc/Depth47.py}\par
\noindent A successful run ends with \texttt{ALL CHECKS PASSED}. The computations in Section~5 are part of the proof and have not been formally verified.

\medskip\noindent\textbf{AI assistance.}
ChatGPT assisted extensively with proof development, code and writing. Reports from Claude Opus 5.6 and Gemini 3.1 Pro informed the revisions. Claude suggested the conditional uniqueness argument, the tests in Proposition~\ref{gap} and the question whether $m d_m\to2$.

\begingroup\fontsize{9}{11.5}\selectfont
\endgroup
\clearpage
\appendix
\section{Exact moment data for dimensions six and seven}
For $m=6$ use the root $h$ isolated in Section~5. For each $y\in\{u,v\}$ the integer $D_y$ and the rows indexed by $j$ specify
\[
 y=D_y^{-1}\sum_{j=0}^{33}c_{y,j}h^j .
\]
The index $j$ is the exponent of $h$. The sixth moment follows from Section~5.1.
\subsection*{Dimension six \quad $y=u$}
\begingroup\fontsize{7.4}{10.8}\selectfont\begin{verbatim}
D_u = 75862836897161764645773197350398357735037585638582476861254347097571328

 j   c_u,j
33   -561850230464022471150495901219192753509362149218693905581539009346240055069385530361
32   -2370750381914117079054695138371186018660155116342887886875854324671191287952152182919
31   56229350592423085625336069405393727442333405468134284904099503234119659090617338867392
30   -206978416513766958083286122106085627986416434378101428032710355669127440624956595517856
29   -2099592214779558702530914484459398401087720252975562726550690176603986345597829498608
28   1678204925652854203060216481983358483318609837091976449795794072153132318514709862802672
27   -4208990392215349758327795330887303488875464490794289085667653026082585538560135267492560
26   2183140369090937899055165898898723485409964754024645001699781099986299713544610365112272
25   9954198767978791750070410050052102433764361970676627558127996243270411846166476968950540
24   -24084611283155899415726199122247046120972961187199971461829728939813399023206086936207468
23   16211211485104299743241201463198483563682484339770996741942963039391868268388135819279520
22   23845632544928906117513622328526700250414271866588215963613012453640577405674060597467328
21   -61014232135417992414184803280875896511729358676106790937832230261123363551329953849896416
20   43696405222075033977636227542219638579881084222707226404156465684741327252011895611122208
19   23979749830452319739567068544697902377144701740845309099035953207482645036947925409212496
18   -73664938732583303162320581198599269616324295395347950185318144633698284730347190536307088
17   55989959991838609728986356701685557863305937249110899223075260883098431041854748556307602
16   1616728462591841341339321894025372694904734603483708089644255300876690775207741408873934
15   -39429945981608653836057036519867728004717150316090603365272837479722777917321170859693952
14   35727850916331872599508840202763253819171283413536693297407750550356496779277363844044640
13   -12523357989296804810438460715245002212569756868194205023397459462614470178695474306926896
12   -4300061909595662057426297465500500901772291959344912240656851792070222107819742086882640
11   8282242718291632794390945955951368642798897923224478993174635186949033273860819131272912
10   -5648284110749801144766818619478226140756628507190597034465363375873921959012748325729104
 9   2508839861523215910908475320492548428682699347979073641813620568593035726855824857887260
 8   -808041459106718337348971622070069192960728519932192852991544306538935381207730779414204
 7   195021102466819559613371082086359586519246004198544791809095675649998871001117119967776
 6   -35481742942492002732631601480126326635643207544926007961618494779534931009953694331008
 5   4818317416001342622403298443388529233423131814260010019351718504559628796015185414272
 4   -476825048159179512675614627453867153696032272392562301223912724619950981140693139520
 3   33010750069557045088701348061981023503490314126364363073492971153130460898667013552
 2   -1495318875393622178188743249342415136038371594518306019608063499079161036366745840
 1   39330807803331759515167985053594540331595008162762874586896871311426475363231679
 0   -451000475497365791584781951712955849822644901067141404349454978278789741748127
\end{verbatim}\endgroup
\clearpage
\noindent{\large\bfseries Dimension six, continued}\par
\subsection*{Dimension six \quad $y=v$}
\begingroup\fontsize{7.4}{10.8}\selectfont\begin{verbatim}
D_v = 606902695177294117166185578803186861880300685108659814890034776780570624

 j   c_v,j
33   -1004729947175858126456385722704159113329772964529326091259060822678590500774930145217
32   -4267837683974669809894288267631235345509692185759155146812314808675060658109051898225
31   100422000478775738536481987348126306754299154743745457495248556211832907387039389823920
30   -367342717663354787522572726957043615253508095467407134635206160003910504406080831902928
29   -13142563987155822847148589237719967592775497114197594037148472177045954840343981021632
28   2997405118379923167882586305102239805396949295903184679274350553729590326256640315721888
27   -7443465483300320702834238848596917723419684112198825449243299238195600794290998223365664
26   3723132769448357215327113346177509373466212002875276882877479631045535068169323484226496
25   17842459247070965918509935312981773999844809968146304155881524784347570222510185427533468
24   -42551442026662106669025554153845355034318369455528572431619575264373041346222143607122724
23   27970357776966748289653026647100508379098864158146020539521003946022953384801977530916304
22   43074860537520586061651637614399347150189966898908850668733481284119953169613569764910096
21   -107742428782835714160466563044751037788931596220303548626171616086396372791519160460533616
20   75578179718890578203601713152531912769676295795400196500418717750896789773306672718294448
19   44118603495014480428577051511698610462150300665960169716902539538640734030190035439179072
18   -130054429894366498275207962322294701059321520689065322186661699473704820200597062385653920
17   97041051931705366428168220665166496109212615328687209964983804569020379148783787871151122
16   4551150219417955903512926975836281892643245686569548060176988741623643452134106347026866
15   -69801678358788044784559822276963762218878153250809916726222372391665005343657298678195632
14   62168659949967423547286656884452839497878413963903381188196980927729868921028076602566480
13   -21242871135556607208717960547395889665511197696315066161692707289092994328615544602197152
12   -7885936735199061054001895951702534255980069842082505949833470915336272763241053610973184
11   14519412635081908797873569681321745836979149507035568440050469280917857596434325066770912
10   -9792718484991296815097447869598852070677230589045100555437057006451795129572088998486528
 9   4317820828345077190201884167499990628864923610570071057936319863702762252292606274231948
 8   -1382164955214231716227077095133403475476735493961279567199373937463444191112196954959028
 7   331742130842463995793240913472435035376327813577896066272768202418549484470760012627504
 6   -60046406744215392526952313492432967286868325585114118822908986250256881865535177889936
 5   8115006322243467578928147559763018448305461090974156914407655639898079466949360545872
 4   -799509698945913902420610201723173715067404090364377630655414091241949378151452362704
 3   55129420962967051797672445901296761740561660704362992848615217211198119708467363072
 2   -2488612785492969207750241344520606225306931180936417118406628139900270617136842528
 1   65268408527847400772944693872804066045949974020748098783093330905447156954223623
 0   -746678508974038349784660467176717387794966835322625319585998209372254913036009
\end{verbatim}\endgroup
\subsection*{Dimension seven}
Here $h$ is the root of $P_7$ in $I_7$. For each column use
$y=(\sum_{j=0}^5 a_{y,j}h^j)/(\sum_{j=0}^6 b_{y,j}h^j)$.

\begin{center}\small
\begin{tabular}{rrrrrrr}\toprule
$j$&$a_{u,j}$&$a_{v,j}$&$a_{w,j}$&$b_{u,j}$&$b_{v,j}$&$b_{w,j}$\\\midrule
0&$444$&$144$&$824484$&$552$&$5964$&$5791908$\\
1&$-3163$&$-1336$&$-8618137$&$-2595$&$-14840$&$-9258577$\\
2&$2804$&$8921$&$29265995$&$-200$&$25565$&$15790283$\\
3&$11999$&$-29161$&$-28657796$&$-5736$&$-107048$&$-80556512$\\
4&$-15524$&$41674$&$-20919254$&$4512$&$188000$&$95447264$\\
5&$-2556$&$-22364$&$35282576$&$8800$&$-117120$&$-34794752$\\
6&---&---&---&$-13312$&$16640$&$11391744$\\
\bottomrule\end{tabular}\end{center}
\end{document}